\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Products of Cubes Uniquely Maximize the Isotropic Constant Among Convex Bodies Determined by Sup Norms of Sufficiently Large Coordinate Blocks},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\tr}{tr}

\title[Convex bodies determined by sup norms of large coordinate blocks]{Products of Cubes Uniquely Maximize the Isotropic Constant Among Convex Bodies Determined by Sup Norms of Sufficiently Large Coordinate Blocks}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25696097}{December 27, 2026, 19:50 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/SCVVS.RKKZW}{mathpreprints.org/SCVVS.RKKZW}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
We prove the sharp symmetric slicing bound for convex bodies
defined by arbitrary convex, coordinatewise downward closed
constraints on the maximum absolute coordinates of disjoint
blocks. Each block must have at least an absolute constant
number of coordinates. Their sizes may differ, and their number
is unrestricted. The isotropic constant is at most $1/\sqrt{12}$,
with equality precisely for products of cubes in the blocks. A
quantitative gain follows from noisy observations of the block
radii. For arbitrary numbers of sufficiently large blocks we also
prove that the expected logarithmic deficit of the intersection of
opposite translates by a random midpoint is at most twice the
original deficit. Both the gap here and twice the entropy excess
of the normalized sum over its cube value are bounded below by
a weighted sum of variances of the permitted radii (each
normalized to mean one) with a double logarithmic factor of sharp
order. For a fixed number of sufficiently large equal blocks,
after normalizing the constraint set so that the product of radii
is maximized at the all-ones vector, we estimate separately the
entropy of the normalized sum and the expected log-determinant of
the conditional covariance of the difference up to an additive
error depending only on the number of blocks, using the covariance
of the block radii. Neither the single-coordinate unconditional
case nor the general symmetric cube conjecture is
settled.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/SCVVS.RKKZW}{mathpreprints.org/SCVVS.RKKZW} and \href{https://github.com/david44hello/paper_block_maxima_cube_slicing/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-27, 19:50 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25696097}{doi:10.5281/zenodo.25696097} (latest \href{https://doi.org/10.5281/zenodo.25696096}{25696096}) \textperiodcentered{} \href{https://github.com/david44hello/paper_block_maxima_cube_slicing/tree/v1}{GitHub v1}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_block_maxima_cube_slicing/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}

For $k\ge1$ let $P\subseteq[0,\infty)^k$ be compact, convex, with nonempty
interior and closed under coordinatewise decrease within the
orthant. For integers $m_1,\ldots,m_k\ge1$ define
\[
 K=K(P;m_1,\dots,m_k)
   =\left\{x\in\prod_{j=1}^k\R^{m_j}:
         (\|x_1\|_\infty,\ldots,\|x_k\|_\infty)\in P\right\},
 \qquad n=\sum_j m_j.
\]
Thus $K$ is an unconditional convex body (when $k=1$, $P$ is a closed interval and $K$ is automatically a cube). We use $\R_+=[0,\infty)$.
A coordinate box for $P$ means $\prod_j[0,a_j]$ with $a_j>0$,
corresponding to a product of cubes for $K$. The symmetric cube
conjecture recalled in \cite[Conjecture~1]{FMS} asks if every
origin-symmetric convex body has isotropic constant at most
$1/\sqrt{12}$.
\begin{itemize}
\item Theorem~\ref{thm:direct} proves this bound with rigidity
for the entire class above once $\min_j m_j$ is sufficiently
large. This threshold is independent of $k$ and $P$. It applies
even to a single constraint involving all the block maxima, with
no restriction on how short a nonempty section can be.
\item Theorem~\ref{thm:midpoint} gives a different comparison
for $m_1=\dots=m_k=m$ sufficiently large depending only on $k$.
After normalization, the covariance of the radii gives an additive approximation with error bounded solely in terms of $k$ (uniformly in $P$) to each of two
quantities arising from intersections of opposite translates.
We prove the signs also when the approximation is too small to
dominate the error.
\item Theorem~\ref{thm:extra} gives a lower bound with no
restriction on the number of blocks for the normalized sum entropy
comparison and for the combined random-intersection gap $\mathcal D(K)$ defined below. It allows
unequal block sizes above an absolute threshold and gives a
double logarithmic gain of sharp order.
\end{itemize}
For $m_j=1$ throughout, the class would contain every unconditional
convex body. The results here do not cover that case.

Let $X,Y$ be independent uniform points in $K$, $\Sigma=\Cov X$,
$r_j=\|X_j\|_\infty$ and $b_j$ the largest radius in block $j$
permitted by $P$ when the other radii are held fixed. Write
$r,b$ for the corresponding vectors and $r',b'$ for the copies
from $Y$. Use natural logarithms. With
$L_K=(\det\Sigma)^{1/(2n)}/|K|^{1/n}$ put
\[
 G(K)=-2n\log(\sqrt{12} L_K)=2\log|K|-n\log12-\log\det\Sigma .
\]
Use the same definition of $G$ for any convex body of positive
volume in this dimension, using its uniform covariance.
Let $s=(X+Y)/2$, $t=(X-Y)/2$, $S=\sqrt2\,\Sigma^{-1/2}s$,
$T'=\sqrt2\,\Sigma^{-1/2}t$ and write $h$ for differential entropy.
Following \cite[(4.1)]{Goel2026RI} for the combined decomposition and \cite[(2.1)--(2.2)]{Goel2026LS} for the two named terms, define (writing $A_*(K)=A_*$ and $B_*(K)=B_*$ when the body is emphasized)
\begin{align*}
 A_*&=2h(S)-n(1+\log 6)=2h(s)-n-\log\det(3\Sigma),\\
 B_*&=\E\log\det\Cov(T'\mid S)+n(1-\log2)
     =n-\log\det\Sigma+\E\log\det\Cov(t\mid s),\\
 \mathcal D(K)&=2G(K)-\E G((K-s)\cap(K+s))=A_*+B_* .
\end{align*}
Indeed given $s$, the difference $t$ is uniform on the indicated
intersection almost surely, with positive definite conditional
covariance, and $h(s)+h(t\mid s)=2\log|K|-n\log2$. All terms
are finite by boundedness of the compactly supported midpoint
density and boundedness of $G$ in fixed dimension by ellipsoid
normalization. These quantities are invariant under separate
positive rescalings of the blocks. They vanish for boxes by the
triangular midpoint density in one dimension.

Earlier comparisons treat random midpoint intersections near parallelepipeds and under sparse constraints \cite[Sections~2, 6, and~10]{Goel2026RI}, as well as unconditional bodies with long coordinate sections \cite{Goel2026LS}. We require no sparsity, no lower bound on section lengths and no restriction on total volume loss; the direct comparison uses exponential observations whose rates depend on the block radii. For the midpoint comparison we extend the analysis of two coupled blocks in \cite[Section~9]{Goel2026LS} to arbitrary $P$, while rederiving the scalar gain reduction of \cite[Section~7]{Goel2026LS}. The number of blocks is fixed (with equal block sizes)
only for the auxiliary concentration lemma and the separate
asymptotics and individual sign of the conditional covariance
comparison in Sections~\ref{sec:relative} and~\ref{sec:midpoint}.

\section{The cube bound for any number of blocks}\label{sec:direct}

In this section scale each block separately so that
$\E b_i=1$ under the actual uniform law on $K=K(P;m_1,\ldots,m_k)$.
This preserves $G$ and the class of admissible sets of radii.
Write $v_i=\Var b_i$ in this normalization. Thus the variance
uses the permitted radius, even though each observation below
uses the realized radius.

\begin{theorem}\label{thm:direct}
There are absolute constants $c>0$ and $m_0\ge 2$ such that
\begin{equation}\label{eq:direct}
 \min_i m_i\ge m_0\quad\Longrightarrow\quad
 G(K)\ge c\sum_{i=1}^k m_i\log(m_i)\,v_i .
\end{equation}
In particular $G(K)\ge0$ in this range, with equality precisely
when $P$ is a coordinate box.
\end{theorem}

The main point is the uniformity in both $k$ and $P$.
We observe exponential random variables whose rates are the actual
block radii. We bound how fast these observations can determine
the permitted radii and how much information each new observation
contributes while these radii are still uncertain. A tail estimate
relative to $v_i$ keeps the argument uniform even for bodies
arbitrarily close to boxes. In this section $c,C$ denote positive
absolute constants that may change between uses.

\subsection*{The information budget}

Use $X_{\hat i}$ to denote all blocks except $X_i$. Given those
blocks, $X_i$ is uniform on a cube of radius $b_i$, so
$r_i=b_i T_i$ with $T_i$ independent of $X_{\hat i}$ and
$\Pr(T_i\le x)=x^{m_i}$ for $0\le x\le1$. The density of $r$
on $P$ is proportional to $\prod_i r_i^{m_i-1}$.
The dual total correlation of the blocks is
\[
                    D_*=h(X)-\sum_i h(X_i\mid X_{\hat i}).
\]
The conditional entropy in the sum is $m_i\E\log(2b_i)$.
The covariance of $X$ is diagonal, with entries $\E b_i^2/3$
in block $i$. It follows that
\begin{equation}\label{eq:directcost}
     G(K)=2D_*-\sum_i m_i\big(\log\E b_i^2-2\E\log b_i\big).
\end{equation}

Given $X$, take independent exponential observations in a fixed
finite order, each observation in block $i$ having density
$r_i e^{-r_i z}$ for $z>0$. Write $Z_i$ for the list in block
$i$ and $Z$ for all observations. Then
\begin{equation}\label{eq:directchain}
 D_*\ge h(Z)-\sum_i h(Z_i\mid X_{\hat i})
       =\sum_{\text{observations in order}}
                          I(Z_{\rm new};X_{\hat i}\mid\mathcal F),
\end{equation}
where $i$ is the block of the new observation and $\mathcal F$
denotes the preceding observations. Indeed subtracting the middle
expression from $D_*$ gives
$h(X\mid Z)-\sum_i h(X_i\mid X_{\hat i},Z)\ge0$, using conditional
independence of the channels and the entropy chain rule.
For the equality, given $X_{\hat i}$ the past observations in
the other blocks are redundant for predicting the new observation
from its own block's past. All entropies used here are finite for
$m_i>2$. The original law and its marginals have bounded densities
and compact support. Observations have finite second moments
by integrability of $r_i^{-2}$ under the radius law and finite
conditional entropies given $X$ by integrability of $\log r_i$.
The Gaussian entropy bound and conditioning give finiteness
also for the intermediate observation entropies.

\subsection*{Variance retained by a batch of observations}

If $q_i$ observations with sum $\lambda_i$ have been made in
block $i$, then the conditional density of the radii on $P$ is
proportional to
\[
                    \prod_i r_i^{m_i+q_i-1}e^{-\lambda_i r_i}.
\]
In this conditional law we use the Brascamp--Lieb variance bound
\begin{equation}\label{eq:directBL}
          \Var g\le\E\sum_i\frac{(r_i\partial_i g)^2}{m_i+q_i-1}
\end{equation}
for bounded functions smooth on the open positive orthant.
For completeness restrict first to $r_i\ge\epsilon>0$ for all
$i$. The negative log density $V$ in this convex domain has
diagonal Hessian with entries $(m_i+q_i-1)/r_i^2$. Put
$A=\nabla g^\top(\nabla^2 V)^{-1}\nabla g$. For $\delta>0$,
\[
                V(r)+u g(r)+u^2(A(r)+\delta)/2
\]
is jointly convex for sufficiently small $|u|$, by the strictly
positive Schur complement at zero and compactness.
Pr\'ekopa's theorem applied to the exponential of its negative,
extended by zero outside the domain in $r$, gives
$\Var g\le\E A+\delta$ by taking the second derivative of
the log integral at zero. Let $\delta,\epsilon$ decrease to zero
to obtain \eqref{eq:directBL}.

Take $l_i=\lfloor m_i/2\rfloor$. In each batch sample $l_i$ new
observations for every $i$, in any fixed order. For a bounded
function $F$ of the radii write $v(j)$ for its average conditional
variance after $j$ complete batches. We claim
\begin{equation}\label{eq:directretain}
                   v(j)\ge\frac1{1+j}\Var F .
\end{equation}
Condition on the past at the start of batch $j+1$, so
$q_i=j l_i$. Let $U$ be the new batch. For a bounded test
$f(U)$ put $g(r)=\E[f(U)\mid r]$ in this conditional law.
We may differentiate the exponential densities locally on positive
rates by exponential domination. The derivative $r_i\partial_i g$
equals the conditional covariance of $f$ with
$l_i-r_i\sum_{a=1}^{l_i}U_{ia}$ given $r$. These centered scores
are conditionally orthogonal with variances $l_i$.
Bessel's inequality and \eqref{eq:directBL} give
\[
  \Var g\le\left(\max_i\frac{l_i}{m_i-1+j l_i}\right)
                    \E\Var(f\mid r)\le\frac1{1+j}\E\Var(f\mid r).
\]
By total variance, $\Var g\le\Var f/(2+j)$.
Also $\Cov(F,f)=\Cov(F,g)$. Taking $f$ to be the conditional
mean of $F$ given $U$ in the current law yields
$(\Var f)^2\le\Var F\Var g$ by Cauchy--Schwarz.
The variance reduction is therefore at most $1/(2+j)$ of the
current variance. Averaging and iterating gives
\eqref{eq:directretain}. At any point during batch $j+1$ the
average conditional variance is at least $\Var F/(2+j)$ by
comparison with the end of the batch.

\subsection*{Tails relative to the variance}

Fix a block and abbreviate $m=m_i$, $B=b_i$, $v=v_i$ and
$\delta=m^{-1/3}$. For all sufficiently large $m$ we have
\begin{equation}\label{eq:directtail}
 v\le C/m,\qquad
 \E\left[\mathbf1_{\{|B-1|>\delta\}}
             \big((B-1)^2+|\log B|\big)\right]\le C e^{-c m^{1/6}}v .
\end{equation}
If $v=0$ this is immediate. Otherwise, applying
\eqref{eq:directBL} before any observations gives
$\Var r_i\le\E r_i^2/(m-1)$. Since $\E r_i=m/(m+1)$ we obtain
$\Var r_i\le C/m$, and hence $v\le C/m$ by $r_i=B T_i$.

The survival function of $B$ under the actual law is log-concave.
Indeed the permitted radius is a concave function on the projection
omitting block $i$ by convexity of $K$. Apply Brunn--Minkowski to
its superlevel sets in $K$. At $1-2\sqrt v$ the survival is at
least $3/4$ and at $1+2\sqrt v$ it is at most $1/4$.
Continuing the logarithmic secant, with the zero tail case immediate,
gives
\[
                  \Pr(B>1+x\sqrt v)\le C e^{-cx}\qquad(x\ge0).
\]
Integrate this bound for $x\ge\delta/\sqrt v\ge c m^{1/6}$,
using $\log B\le B-1\le (B-1)^2/\delta$ on the upper tail.
This gives its part of \eqref{eq:directtail}.

For the lower tail, write $S_0(x)$ for the survival of $B$ under
\emph{uniform probability on the projection} omitting block $i$.
It too is log-concave. By slicing, the density $f$ of $r_i$ is
proportional to $x^{m-1}S_0(x)$, hence log-concave. For large
$m$ it is nondecreasing up to $z=1-\delta/4$. Otherwise it would
be nonincreasing on $[z,\infty)$, so the mass on
$[1-\delta/4,1-\delta/8]$ would be at least half that on
$[1-\delta/8,1+\delta/8]$. This contradicts the mean and variance
of $r_i$ by Chebyshev's inequality.

On the interior of the positive survival interval let
$h_0=-(\log S_0)'$, nonnegative and nondecreasing almost everywhere.
The monotonicity of $f$ up to $z$ gives $h_0\le(m-1)/z$ almost
everywhere below $z$, by approaching $z$ from the left.
The actual law of $B$ reweights its projection law proportionally
to $B^m$. Thus below the maximum its density is proportional to
$x f(x)h_0(x)$, since $\log S_0$ is locally absolutely continuous
in the interior and $B>0$ almost surely.

For $0<x\le1-\delta$ put $y=x+\delta/4$. Throughout $[x,y]$
we have almost everywhere
\[
 \frac{d}{da}\log(a^m S_0(a))
       \ge\frac m a-\frac{m-1}z\ge\frac{m\delta}{2a}.
\]
Consequently the actual density of $B$ at $x$ is at most
$(x/y)^{m\delta/2}$ times that at $y$, almost everywhere.
Even multiplied by $1+|\log x|$, this factor is bounded by
$C e^{-c m\delta^2}$ since $\log(y/x)=\int_x^y t^{-1}\,dt\ge y-x=\delta/4$ (as $y<1$) and
$y\ge\delta/4$. Integrate and use that the translated interval
has actual mass at most $16v/(9\delta^2)$ by $1-y\ge3\delta/4$.
This proves \eqref{eq:directtail}. In particular, by Taylor
on the central interval and \eqref{eq:directtail} outside it,
$\E(B-1-\log B)\le C v$. Restoring arbitrary block scales gives
\begin{equation}\label{eq:directlog}
          -\E\log\left(\frac{b_i}{\E b_i}\right)
                  \le C\Var\left(\frac{b_i}{\E b_i}\right).
\end{equation}

\subsection*{Information from a single additional observation}

Return to $\E B=1$. In block $i$ we use the observations in
batches $1\le j+1\le\lfloor m^{1/4}\rfloor$.
For a new observation in one of these batches let $q$ be the
number of preceding observations in this block and $\lambda$
their sum. Thus $q\le m^{5/4}$. The event
$\mathcal T=\{|\lambda-q|\le m/8\}$ is known from the past, and
\begin{equation}\label{eq:directsum}
         \E[(B-1)^2\mathbf1_{\mathcal T^c}]
                               \le C e^{-c m^{1/6}}v .
\end{equation}
Indeed given $B$, the sum has the law of $\Gamma_q/(B T_i)$
for a sum $\Gamma_q$ of $q$ independent unit rate exponentials
independent of $T_i$. For $|B-1|\le\delta$, $T_i\ge1-\delta$
and $|\Gamma_q-q|\le m/32$, the event $\mathcal T$ holds
for large $m$ since $m^{5/4}\delta=o(m)$. The excluded probability
given a central $B$ is exponentially small by the law of $T_i$
and, for $q>0$,
\[
             \Pr(|\Gamma_q-q|>m/32)\le
                         2\exp(-c\min(m^2/q,m)).
\]
This follows from $\E e^{u(\Gamma_q-q)}\le e^{qu^2}$ for
$|u|\le1/2$ by the exponential Markov bound. For $q=0$
there is no exception. Use \eqref{eq:directtail} outside
the central range to obtain \eqref{eq:directsum}.

Given the past $\mathcal F$ and the other blocks $X_{\hat i}$,
the conditional density of the rate $x=r_i$ is proportional to
$w(x)=x^{m+q-1}e^{-\lambda x}$ on $0<x<B$. Thus the probability
that the new observation exceeds one is
\[
               f(B)=\frac{\int_0^B e^{-x}w(x)\,dx}{\int_0^B w(x)\,dx}.
\]
On $\mathcal T$, uniformly for $|B-1|\le\delta$,
\begin{equation}\label{eq:directinverse}
       -f'(B)=\frac{w(B)}{\int_0^B w(x)\,dx}
                              (f(B)-e^{-B})\ge c>0 .
\end{equation}
In fact $(\log w)'(x)=(m+q-1)/x-\lambda$ is at least $m/2$
on $(0,B]$ and at most $2m$ on $[B-2/m,B]$, by $q\delta=o(m)$.
Hence $\int_0^B w(x)\,dx\le2w(B)/m$ and the interval
$[B-2/m,B-1/m]$ carries at least a constant fraction of the mass.
On this interval $e^{-x}-e^{-B}\ge c'/m$, giving
\eqref{eq:directinverse}.

On $\mathcal T$ take the inverse of $f$ on the central interval
and extend it to $[0,1]$ by constant endpoint values.
It is Lipschitz with an absolute constant. Predict $B$ by this
inverse applied to $\E[f(B)\mid\mathcal F]$ on $\mathcal T$,
and by one otherwise. On $\mathcal T$ with $B$ outside the central
interval the squared error is at most $4(B-1)^2$. Comparing
the mean squared error with that of the conditional expectation
and using \eqref{eq:directtail} and \eqref{eq:directsum} gives
\[
    \E\Var(B\mid\mathcal F)\le C\E\Var(f(B)\mid\mathcal F)
                                  + C e^{-c m^{1/6}}v .
\]
The left side is at least $v/(2+j)$ by \eqref{eq:directretain}
and the estimate during a batch, since $B$ is a function of $r$.
Keep just the event that the new observation exceeds one.
By data processing and the lower bound of twice the squared
probability difference for binary relative entropy,
\[
 I(Z_{\rm new};X_{\hat i}\mid\mathcal F)
               \ge2\E\Var(f(B)\mid\mathcal F)\ge c v/(2+j),
\]
where the exponential error is absorbed since $j<m^{1/4}$.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:direct}]
Run full batches up to the largest of the required counts,
discarding only the nonnegative information contributions after
each block's own count. As $l_i\ge m_i/3$, summing the harmonic
bound in \eqref{eq:directchain} gives
\[
                      D_*\ge c\sum_i m_i\log(m_i)v_i .
\]
In \eqref{eq:directcost}, use $\log\E b_i^2\le v_i$ and
\eqref{eq:directlog}. Increasing the absolute threshold proves
\eqref{eq:direct}. Equality in the cube bound requires every
$v_i=0$. Each conditional block law is then a fixed uniform cube
law, giving independence. The closed support is the product of
these cubes, hence $P$ is a coordinate box. Conversely such a
box gives equality.
\end{proof}

\section{Keeping the width variance on a common set}\label{sec:relative}

We now take all block sizes equal to $m$. Let $\mathbf1=(1,\dots,1)\in\R^k$,
and write $\mathbf1_E$ for the indicator of an event $E$. We use a different
normalization, scaling the radii so that their product on $P$
is maximal at $\mathbf1$. Such a maximizer before scaling is
positive and unique by strict concavity of the sum of logarithms.
In particular $[0,1]^k\subseteq P$ and $\sum_j r_j\le k$ on $P$
by the first variation. Put $\sigma^2=\|\Cov r\|_{\rm op}$ (operator norm) and
$v=\max_j\Var b_j$.

\begin{lemma}\label{lem:relative}
For fixed $k$ and every $\epsilon>0$ there is $L=L(k,\epsilon)$
such that, uniformly in $P$ for all sufficiently large $m$,
\[
 \E\left[(b_j-\E b_j)^2\mathbf1_{\{
          \max_l\max(|r_l-1|,|b_l-1|)>L\sigma\}}\right]\le\epsilon v
                   \quad(1\le j\le k).
\]
\end{lemma}
\begin{proof}
We give the argument assuming the elementary bounds
\begin{equation}\label{eq:relinput}
 \sigma\ge c_k/m,\qquad |\E r_j-1|\le C_k\sigma
\end{equation}
proved below. All constants in this proof may depend on $k$.
Since $r_j=b_j T_j$ with $T_j$ independent of $b_j$ and
$\Pr(T_j\le u)=u^m$ for $0\le u\le1$, we have
$v\le4\sigma^2$ and $|\E b_j-1|\le C\sigma$.

First fix a block and write $B=b_j$, $M=\E b_j$, $v_j=\Var b_j$.
For large $A$ we claim
\begin{equation}\label{eq:relone}
 \E[(B-M)^2\mathbf1_{\{|B-M|>A\sigma\}}]\le C e^{-cA}v_j .
\end{equation}
We may assume $v_j>0$. The upper tail follows by integrating
the log-concave survival bound
$\Pr(B>M+x\sqrt{v_j})\le C e^{-cx}$ for $x\ge0$, obtained as
in the preceding section. This bound also gives
$\E[(B-M)_+^4]\le C v_j^2$.

For the lower tail let $S(x)$ be the survival function of $B$
under uniform probability on the projection omitting block $j$.
The radius density $f(x)$ is proportional to $x^{m-1}S(x)$
and is log-concave. As in the preceding section, the density
of $B$ under the actual law below its maximum is proportional
to $x f(x) h(x)$ where $h=-(\log S)'$ is nonnegative and
nondecreasing. There can be an atom at the maximum only.
For $x\le M-A\sigma$, $x>0$, put $y=x+A\sigma/2$.
For sufficiently large $A$,
\[
                       f(x)\le C e^{-cA}f(y).
\]
Indeed put $\mu=\E r_j$. In $[\mu-2\sigma,\mu+2\sigma]$
there is a point where $f\ge3/(16\sigma)$ by Chebyshev.
If the claimed range of $x$ is nonempty, the interval
$[\mu-10\sigma,\mu-9\sigma]$ lies inside the positive support
and there is a point in it where $f\le1/(81\sigma)$.
The secant between the two points bounds the slope of
$\log f$ below by $c/\sigma$ to their left, which includes
$[x,y]$ because $|M-\mu|\le C\sigma$.
As $xh(x)$ is nondecreasing, the same ratio bound holds for
the density of $B$. Integrate with $(M-x)^2\le4(M-y)^2$
to prove \eqref{eq:relone}.

Take $A=L/4$ for large $L$. On the event that some $b_l$
differs from one by more than $L\sigma/2$, the maximum squared
deviation from the respective means is at most
$\sum_l(b_l-\E b_l)^2\mathbf1_{\{|b_l-\E b_l|>A\sigma\}}$.
This costs $Ce^{-cL}v$ by \eqref{eq:relone}. In all other cases
the bad event in the lemma requires some
$T_l<1-L\sigma/(2k)$, of probability at most $e^{-cL}$ by
\eqref{eq:relinput} and $b_l\le k$. For a positive deviation
of $B$ use Cauchy--Schwarz and the fourth moment above.
For a negative deviation, condition on all radii except $r_l$.
If $l=j$ then $B$ is fixed. Otherwise $(M-B)_+^2$ is
nondecreasing in $r_l$ by downward closure, whereas the event
of small $T_l$ has a nonincreasing indicator. Their conditional
covariance is nonpositive and the conditional probability
is the same as the unconditional one. This costs at most
$e^{-cL}v_j$ for each $l$. Summing proves the lemma.
\end{proof}

\section{The two midpoint comparisons for equal blocks}\label{sec:midpoint}

Here $k$ is fixed and $m_1=\cdots=m_k=m$. The compact convex
down-set (closed under coordinatewise decrease in $\R_+^k$) $P\subset\R_+^k$ has nonempty interior and may depend on $m$.
Rescale each block separately so that the product of the radii on $P$
is maximized at $\mathbf1$. The maximizer before rescaling is unique
by strict concavity of the sum of logarithms on the positive orthant.
By the first variation and downward closure,
\[
        [0,1]^k\subseteq P\subseteq\{r\ge0:\ \textstyle\sum_j r_j\le k\}.
\]
Use this normalization for $\Gamma=\Cov r$, where
$r_j=\|X_j\|_\infty$, and let $I$ denote the identity matrix of the appropriate size (here $k\times k$). Write $K=K(P;m,\ldots,m)$.

\begin{theorem}\label{thm:midpoint}
Uniformly over $P$, as $m\to\infty$,
\begin{equation}\label{eq:mpasym}
 \begin{aligned}
     A_*(K)&=\log\det(I+m\log m\,\Gamma)+O_k(1),\\
     B_*(K)&=\log\det(I+m\log m\,\Gamma)+O_k(1).
 \end{aligned}
\end{equation}
There is an $m_0(k)$ such that for $m\ge m_0(k)$ both quantities
are strictly positive unless $P$ is a coordinate box, in which case
both vanish.
\end{theorem}

\begin{corollary}\label{cor:polytope}
For a fixed polytope $P$ let $D$ be the dimension of
$P\cap\{\sum_j r_j=k\}$ in the above normalization. Then, as $m\to\infty$,
\[
 \begin{aligned}
  G(K)&=D\log m+O_P(1),\\
  A_*(K)&=D\log\log m+O_P(1),\qquad
  B_*(K)=D\log\log m+O_P(1).
 \end{aligned}
\]
In particular $\mathcal D(K)=2D\log\log m+O_P(1)$.
\end{corollary}

The two-block example of \cite[Section~9]{Goel2026LS} has $D=1$.
For general $P$ the eigenvalues of $\Gamma$ can occur at several
scales. We first compare each with $1/(m\log m)$ to obtain
\eqref{eq:mpasym}. When the determinant stays bounded we need
an additional estimate, based on the overlap of the midpoint
laws at different radii. Throughout the proof $c,C$ denote
positive constants depending at most on $k$, which may change
from line to line.

\subsection*{Concentration of the radii}

Set
\[
     \tau=m^{-1/2},\qquad \alpha=(m\log m)^{-1/2},
                 \qquad \sigma^2=\|\Gamma\|_{\rm op}.
\]
The density of $r$ is proportional to $\prod_j r_j^{m-1}$ on $P$.
For any unit vector $e$, writing $\sigma_e^2=e^\top\Gamma e$, we have
\begin{equation}\label{eq:mpradius}
 \Pr(|e\cdot(r-\mathbf1)|>u\sigma_e)\le C e^{-cu}\quad(u\ge0),
       \qquad c/m\le\sigma_e\le C\tau .
\end{equation}
Also, in an orthonormal eigenbasis, the density of any subset of
the coordinates is at most $C$ times the product of their reciprocal
standard deviations.

Here is a justification uniform over $P$. Translate the mode to
zero and take the closed level body $L$ at $1/\mathrm e$ of the
maximum density $M$. At gauge $u>1$ relative to $L$ the density is
at most $Me^{-u}$ by log-concavity, with zero density outside the
support. Hence $c\le M|L|\le C$. In covariance identity position
each directional width of $L$ is between positive constants.
The lower bound follows from the gauge tail and variance one.
For the upper bound contract $L$ by a factor $1/4$ about each
extremal point in this direction. Both pieces have probability
bounded below and are separated by half the width. Thus $L$ is
in a bounded ball and contains a simplex of volume bounded below,
by successively taking vertices at a definite distance from the
affine span of the preceding ones. This bounds $M$ above in these
coordinates, giving a density envelope $Ce^{-c|x|}$ about the mode.
Integration gives the tail and projected density estimates.
In the original coordinates the level body about $\mathbf1$ lies
within distance $C\tau$ of $\mathbf1$, since on $P$
\[
           \sum_j\log r_j\le\sum_j(r_j-1)-c|r-\mathbf1|^2.
\]
It contains $[1-c/m,1]^k$ for $c$ small by substitution. The width
bounds after whitening now give \eqref{eq:mpradius}, which in
particular implies \eqref{eq:relinput} by integration.

We also use
\begin{equation}\label{eq:mpwidth}
 \E\sum_j(1-r_j)=O_k(1/m),\qquad
                  \Pr(b_j-r_j>u/m)\le C e^{-cu}\quad(u\ge0).
\end{equation}
For the first assertion, the mean negative log density relative to
the peak is bounded by a dimension constant. Indeed the superlevel
set at depth $u\ge1$ is contained in the dilation $uL$ about the
mode, so integrate over successive unit depth bands. Now use
$-\sum_j\log r_j\ge\sum_j(1-r_j)$.
For the second, $b_j$ is the maximum allowed radius given the other
blocks and $r_j/b_j$ conditionally has distribution function $z^m$
on $[0,1]$, with $b_j\le k$.

On events where any radius or width differs from one by a fixed
positive amount, fixed powers of $|\log r_j|$ and $|\log b_j|$
have exponentially small integrals in $\sqrt m$. Indeed for
$r_j<1/(2k^k)$ use $\prod_l r_l\le k^{k-1}r_j$, the normalizing
integral at least $m^{-k}$ and $b_j\ge r_j$. Elsewhere apply
\eqref{eq:mpradius} and \eqref{eq:mpwidth}. We also use the
resulting moment bounds about one of order $O_k(\tau^a)$ for
any fixed positive integer power $a$ used below.

\subsection*{One block given the others}

Write $r',b'$ for the copies from $Y$, and put
\[
        R_j=(b_j+b'_j)/2,\qquad H_j=(b_j-b'_j)/2.
\]
Given the other original blocks of both points, the coordinates
of midpoint block $s_j$ are independent with density
\[
  f_j(u)=\ell_j(u)/(b_jb'_j),\qquad
  \ell_j(u)=(R_j-\max(|u|,|H_j|))_+ .
\]
Given also $s_j$, the difference coordinates $t_{ji}$ within this
block are independent uniforms with half-lengths $\ell_j(s_{ji})$
and centers $\operatorname{sign}(H_j s_{ji})\min(|H_j|,|s_{ji}|)$,
by intersecting intervals. These conditional statements hold
also given just $b_j,b'_j$ in place of the other original blocks.
We use independence only within the indicated block.

For $l=\min(b_j,b'_j)$, $h_0=\max(b_j,b'_j)$, integration on
the plateau and two ramps gives
\[
  2h(f_j)=2\log h_0+l/h_0,\qquad
  \int f_j\log\ell_j^2=2\log l-l/h_0 .
\]
These expressions differ from $1+\log b_j+\log b'_j$ and
$-1+\log b_j+\log b'_j$, respectively, by
$O((b_j-b'_j)^2)$ for widths within $1/8$ of one. By
\eqref{eq:mpwidth}, $\sum_j\E(b_j-1)=O_k(1/m)$. Taylor expansion
and the tail bounds therefore give
\begin{equation}\label{eq:mptrap}
 2m\sum_j\E h(f_j)=km+O_k(1),\quad
 m\sum_j\E\int f_j\log\ell_j^2=-km+O_k(1).
\end{equation}
Likewise $\sum_j\log\E b_j^2=O_k(1/m)$. The covariance of $X$
is diagonal with entries $\E b_j^2/3$ repeated $m$ times. Thus
with $P_s=3\Cov(t\mid s)$ we have
\begin{equation}\label{eq:mpnorm}
  A_*=2h(s)-km+O_k(1),\qquad B_*=km+\E\log\det P_s+O_k(1).
\end{equation}

\subsection*{Estimating two combinations of the radii}

We give details of the scalar estimates used below, following
\cite[Section~9]{Goel2026LS}. Set $L_0=\log(m^{1/4}/2)$ and use the
function $\psi(x)=1/(1-|x|)$ for $1/2\le |x|\le1-m^{-1/4}$,
zero elsewhere. In each block, using any $m-1$ midpoint
coordinates, let $\bar\psi$ be their sample mean of $\psi$.
Project
\[
              1+\frac{\bar\psi-2(1/2-m^{-1/4})}{2L_0}
\]
onto $[7/8,9/8]$ to form $\widehat R_j$. Then
\begin{equation}\label{eq:mpscore}
        \E|\widehat R_j-R_j|^2\le C\alpha^2,\qquad
        \E|\widehat R_j-R_j|^4\le C\tau^4.
\end{equation}
Indeed consider $|b_j-1|,|b'_j-1|\le m^{-1/4}/2$, an event
with complementary probability $O_k(e^{-c m^{1/4}})$.
The conditional mean of $\bar\psi$ given the two widths is
\[
       \frac{2}{b_j b'_j}
                   \big(1/2-m^{-1/4}+(R_j-1)L_0\big).
\]
The conditional bias before projection is therefore bounded by
$C(|b_j-1|+|b'_j-1|)(L_0^{-1}+|R_j-1|)$ in magnitude.
The second and fourth moments of one $\psi$ are at most
$CL_0$ and $C\sqrt m$ by integrating against $f_j$.
By independence the centered sample mean has conditional variance
at most $CL_0/m$ and fourth moment at most
$C(L_0^2/m^2+\sqrt m/m^3)$. The moment bounds for the radii
and boundedness after projection prove \eqref{eq:mpscore}.

Write $\ell_{ji}=\ell_j(s_{ji})$. Define the $k$ by $km$ matrix
$C_s$ supported in the respective blocks of its rows, with
\[
 (C_s)_{j,ji}=\frac{\operatorname{sign}(s_{ji})\psi(s_{ji})^2}{2mL_0},
       \qquad D_s=\operatorname{diag}\big(\E[\ell_{ji}^2\mid s]\big).
\]
This matrix gives the following estimate for $H$ from $t$.
\begin{equation}\label{eq:mpshift}
      \E\big[|C_s t-H|^2+\tr(C_s D_s C_s^\top)\big]\le C\alpha^2.
\end{equation}
To see this, condition on $b_j,b'_j,s_j$ in block $j$.
On the same event for the two widths as above, the conditional
mean of $(C_s t)_j$ is $H_j$ times the sum of the absolute
coefficients in that row. Given just $b_j,b'_j$ this sum has mean
\[
           \frac1{b_j b'_j}\left(1+
                      \frac{(R_j-1)(m^{1/4}-2)}{L_0}\right)
\]
and variance $O_k(\sqrt m/(mL_0^2))$ by integration on the ramps.
Thus the squared error from this mean term integrates to
$O_k(\alpha^2)$ by the fourth moment bounds on $H_j,b_j-1,b'_j-1$.
The variance given $b_j,b'_j,s_j$ is
$\sum_i(C_s)_{j,ji}^2\ell_{ji}^2/3$ by conditional independence.
Its integral is $O_k(\alpha^2)$ since on the indicated event
$\psi(x)^4\ell_j(x)^2\le C\psi(x)^2$ and $\int f_j\psi^2\le CL_0$.
The omitted event costs exponentially little even with polynomial
factors. Averaging the same sum by conditioning on $s$ gives the
trace estimate in \eqref{eq:mpshift}.

\subsection*{The entropy of the midpoint}

Take an orthonormal eigenbasis of $\Gamma$ ordered by decreasing
standard deviations $\sigma_1,\ldots,\sigma_k$. Let $U$ be the
matrix of columns with $\sigma_j\ge\alpha$, $d$ their number,
and $V$ the remaining columns. Put
\[
             J_m=2\sum_{j=1}^d\log(\sigma_j/\alpha).
\]
This differs from $\log\det(I+m\log m\,\Gamma)$ by at most
$k\log2$. We use $H_{\rm disc}$ for discrete entropy and $I$
for mutual information.

Round each $R_j$ upwards on a grid of mesh $\alpha$ and call
the resulting integer indices $N_j$, with vector $N$.
We claim
\[
               h(s)\le H_{\rm disc}(N)+km/2+C\le J_m/2+km/2+C.
\]
For the first inequality, given both widths within $1/8$ of one,
compare $f_j$ to the triangle $g(x)=(R'-|x|)_+/(R')^2$ at the
rounded radius $R'$ for that block. We have
\[
      D_{\rm KL}(f_j\Vert g)\le\int_{\{g>0\}}(f_j-g)^2/g
                 \le C\big(\alpha^2\log(\mathrm e/\alpha)+H_j^2\big).
\]
Indeed replacing $1/(b_jb'_j)$ in $f_j$ by $1/(R')^2$ costs
$O_k((\alpha+H_j^2)^2)$ in squared norm. Replacing the plateau
by a ramp costs $O_k(|H_j|^3)$, and the two triangular numerators
differ by at most $\min(\alpha,R'-|x|)$ on the reference interval.
This gives the logarithm by integration. The expected divergence
for the product of $m$ such coordinates on this event is bounded.
By the relative entropy chain rule, it bounds the corresponding
conditional mutual information after rounding. Including the
indicator of the event costs at most $\log 2$. Its complement
costs $o(1)$ by bounded support for the entropy upper bound and
the logarithm estimates for the conditional entropy. Hence
\[
   h(s_j\mid N_j)=m\E h(f_j)+I(s_j;(b_j,b'_j)\mid N_j)
                    \le m\E h(f_j)+C .
\]
Sum and use $h(s)\le H_{\rm disc}(N)+\sum_j h(s_j\mid N_j)$.

To bound $H_{\rm disc}(N)$ round $U^\top(R-\mathbf1)$ on the
same mesh. Its discrete entropy is at most $J_m/2+C$.
Indeed the variance in mesh units is at most $C\sigma_j^2/\alpha^2$
in direction $j$ by \eqref{eq:mpwidth}. Add independent uniform
noise on $[0,1]$ to each rounded index and use the Gaussian
entropy bound. Since $\E|V^\top(R-\mathbf1)|^2\le C\alpha^2$
by \eqref{eq:mpradius} and \eqref{eq:mpwidth}, reconstructing $N$
from the rounded vector by applying $U$, adding $\mathbf1$ and
rounding again has bounded mean squared index error. The same
noise argument bounds the remaining entropy by a constant.

For a matching lower bound let $E$ be the event that in every
block the two indices attaining the maxima of absolute coordinates
for $X,Y$ are distinct. It is independent of $r,r'$ and has
probability $(1-1/m)^k$. Conditional on $r,r'$ and these distinct
indices and their signs, in each block all but two midpoint
coordinates have trapezoid densities with radii $r_j,r'_j$.
The other two are shifted uniforms of lengths $r_j,r'_j$.
All these coordinates are conditionally independent, by integration
on the faces of the respective cubes. Thus
$h(s\mid r,r',E)\ge km/2-C$ by the proof of \eqref{eq:mptrap}
with actual radii. Also $h(s\mid E^c)\ge-Cm$ since
$\Pr(E^c)\asymp_k1/m$ and the midpoint density before conditioning
is bounded by $2^{km}/|K|\le1$. With $J=I(s;(r,r')\mid E)$ we get
\begin{equation}\label{eq:mpinfo}
                 h(s)\ge km/2-C+\Pr(E)J.
\end{equation}

For $d>0$ put
\[
       A=U^\top((r+r')/2-\mathbf1),\qquad B=U^\top(r-r')/2 .
\]
The density of $A$ is bounded by $C\prod_{j\le d}\sigma_j^{-1}$
by projection and convolution. The estimate $U^\top(\widehat R-\mathbf1)$
has squared error $O_k(\alpha^2)$ in expectation by
\eqref{eq:mpscore} and \eqref{eq:mpwidth}, also conditional on $E$.
Hence $h(A\mid s,E)\le d\log\alpha+C$ and
\[
       J\ge I(s;A\mid E)\ge
         \sum_{j\le d}\log\sigma_j-d\log\alpha-C=J_m/2-C .
\]
This last bound also holds at $d=0$. The entropy upper bound and
\eqref{eq:mpinfo} yield $A_*=J_m+O_k(1)$ by \eqref{eq:mpnorm},
and $J\le J_m/2+C$, since $J_m=O_k(\log\log m)$.
For $d>0$ the joint density of $A,B$ under $E$ is bounded by
$C\prod_{j\le d}\sigma_j^{-2}$ by independence of the radii.
It follows that
\begin{equation}\label{eq:mpunseen}
 h(B\mid s,E)\ge h(A,B\mid E)-J-h(A\mid s,E)
                              \ge\sum_{j\le d}\log\sigma_j-C.
\end{equation}

\subsection*{Upper bound for the conditional covariance}

In each block let $\widehat R_{ji}$ be the estimator using the
other midpoint coordinates of the block, and put
\[
     w_{ji}=\max(\tau,\widehat R_{ji}-|s_{ji}|),\qquad
                  \phi(x)=x-1-\log x .
\]
We need
\begin{equation}\label{eq:mpweight}
       \E w_{ji}^{-2}\le C\log m,\qquad
       \E\phi(\ell_{ji}^2/w_{ji}^2)\le C/m .
\end{equation}
Condition on $b_j,b'_j$ and the other observations in block $j$.
First take both widths within $1/8$ of one. Write
$e=|\widehat R_{ji}-R_j|$, $a=\tau+e$ and $v=R_j-|s_{ji}|$.
On the plateau $\ell_{ji},w_{ji}$ are bounded above and away
from zero with difference at most $e+|H_j|$. Hence the second
conditional integral there costs $O_k(e^2+H_j^2)$.
On the ramps $\ell_{ji}=v$ and the density is at most $Cv$.
For $v>2a$ the two lengths are comparable with difference at
most $e$, giving costs at most $C\log m$ and $Ce^2\log m$
by integration and Taylor's inequality. For $v\le2a$ we have
$\tau\le w_{ji}\le 3a$. The costs are at most $Ca^2/\tau^2$ and
\[
      C\int_0^{2a} v\big(1+a^2/\tau^2+\log(3a/v)\big)\,dv
                                  \le C a^4/\tau^2 .
\]
Now use \eqref{eq:mpscore}. For the omitted widths the reciprocal
square and the ratio in $\phi$ are $O_k(m)$, and the absolute
logarithm costs at most $C(1+\log m+|\log b_j|+|\log b'_j|)$
in conditional mean by integrating the plateau and ramps.
The logarithm estimates above prove \eqref{eq:mpweight}.

Let $Z$ be the $km$ by $k$ matrix whose $j$-th column is supported
on block $j$ with entries $\operatorname{sign}(s_{ji})$. Put
\[
        \Omega=\Gamma+\alpha^2 I,\qquad
        M=\operatorname{diag}(w_{ji}^2)+Z\Omega Z^\top .
\]
The determinant lemma and Jensen's inequality give
\begin{align*}
    \E\log\det M
       &\le\sum_{ji}\E\log w_{ji}^2+\log\det(I+C\Omega/\alpha^2)\\
       &\le\sum_{ji}\E\log w_{ji}^2+J_m+C ,
\end{align*}
since $\E[Z^\top\operatorname{diag}(w_{ji}^{-2})Z]
\preceq C m\log m\,I$ by \eqref{eq:mpweight}.
The conditional mean of $t$ is zero given $s$, so the tangent
bound on log determinant gives
\[
          \E\log\det P_s
               \le \E\log\det M+3\E[t^\top M^{-1}t]-km .
\]
By completing the square,
\[
     t^\top M^{-1}t
       =\min_h\left(h^\top\Omega^{-1}h+
                    \sum_{ji}(t_{ji}-(Zh)_{ji})^2/w_{ji}^2\right).
\]
Test $h=H$ pointwise. The first term has bounded expectation
since $\E|b-r|^2=O_k(m^{-2})$ and $(r-r')/2$ has covariance
$\Gamma/2$. For the sum, condition within each block on its two
widths and its midpoint. The residuals have variance
$\ell_{ji}^2/3$ and means bounded in magnitude by
$|H_j|\mathbf1_{\{|s_{ji}|<|H_j|\}}$. Where the latter is nonzero
and the widths are within $1/8$ of one, $w_{ji}$ is bounded below.
Hence the means cost $O_k(1)$ in total by $\E H_j^2\le C/m$ and
the tail estimates. Consequently
\[
 \E\log\det P_s
  \le \sum_{ji}\E\big[\log\ell_{ji}^2+\phi(\ell_{ji}^2/w_{ji}^2)\big]
                                  +J_m+C\le -km+J_m+C
\]
by \eqref{eq:mpweight} and \eqref{eq:mptrap}.

\subsection*{Lower bound for the conditional covariance}

Recall $D_s$ from \eqref{eq:mpshift}. Let
$\lambda_1\ge\cdots\ge\lambda_{km}$ be the eigenvalues of
$P_0=D_s^{-1/2}P_sD_s^{-1/2}$. These matrices are positive
definite almost surely. Each diagonal entry of $P_0^{-1}$ is
at most one. Indeed put the corresponding coordinate last in a
Schur complement calculation. Its residual variance in $t$ after
linear prediction from all others, multiplied by three, is at
least $\E[\ell_{ji}^2\mid s]$ by conditioning on all those other
differences. They and $s$ fix the opposite blocks of $X,Y$.
Therefore $\tr P_0^{-1}\le km$ and
\[
          \log\det P_s\ge
             \log\det D_s+\sum_{j=1}^d\log_+\lambda_j-d ,
\]
where $\log_+x=\max(0,\log x)$. Use $\log x\ge1-1/x$ after
setting aside the leading at most $d$ eigenvalues above one.
Jensen and \eqref{eq:mptrap} give $\E\log\det D_s\ge-km-C$.
This suffices if $d=0$.

For $d>0$ put $J_0=U^\top C_s$ and
\[
   Q_s=\E[BB^\top\mid s],\qquad
   e_s=\E[|J_0t-B|^2\mid s],\qquad
   a_s=\tr(J_0 D_s J_0^\top).
\]
By \eqref{eq:mpwidth} and \eqref{eq:mpshift},
$\E(e_s+a_s)\le C\alpha^2$. Since
$Q_s\preceq 2e_s I+(2/3)J_0P_sJ_0^\top$, and the $j$-th largest
eigenvalue of $J_0P_sJ_0^\top$ is at most $a_s\lambda_j$ by the
singular value bound for $J_0D_s^{1/2}P_0^{1/2}$, we get
\begin{align*}
 \E\log\det(I+Q_s/\alpha^2)
    &\le\E\sum_{j=1}^d\log_+\lambda_j
                      +d\E\log(1+2(e_s+a_s)/\alpha^2)\\
    &\le\E\sum_{j=1}^d\log_+\lambda_j+C .
\end{align*}
By concavity of log determinant we can bound the left side below
by conditioning further on $E$ or its complement, weighted by the
posterior probabilities $\Pr(E\mid s)$ and $\Pr(E^c\mid s)$. On $E$ use
the Gaussian entropy bound with the conditional second moment.
The regularized logarithm is nonnegative on $E^c$, and integrating
the posterior weight $\Pr(E\mid s)$ over $s$ recovers the
unconditional probability $\Pr(E)$.
Thus by \eqref{eq:mpunseen} the left side is at least
\[
      \Pr(E)\big(2h(B\mid s,E)-d\log(2\pi\mathrm e\alpha^2)\big)
                           \ge J_m-C .
\]
Together with \eqref{eq:mpnorm} this completes \eqref{eq:mpasym}.

\subsection*{Overlap at bounded signal}

By \eqref{eq:mpasym} the strict signs hold if $\sigma>K_0\alpha$
for some sufficiently large $K_0$ depending only on $k$. Suppose
$\sigma\le K_0\alpha$. Put $v=\max_j\Var b_j$. If $v=0$, each
conditional block law given the others is a fixed cube law and
the joint law is a product. By equality of closed supports $P$
is then a box. Conversely for boxes both comparisons are equalities.

Take $v>0$ and fix $j$ attaining this maximum. For a single coordinate
$i$ in this block write $w=s_{\widehat{ji}}$ for all the other
midpoint coordinates. Put $\theta=(r_{\hat j},r'_{\hat j})$ and
$Z_0=b_j+b'_j$, a function of $\theta$. Define
$N_0=\{|b_j-1|,|b'_j-1|\le\tau/4\}$. We claim
\begin{equation}\label{eq:mpoverlap}
          \E[\Pr(N_0\mid w)\Var(Z_0\mid w,N_0)]\ge c v .
\end{equation}

For fixed large $M_0$ let $\Theta$ be the event that $b_j,b'_j$
and the radii in $\theta$ are all within $M_0\sigma$ of one.
For an independent copy of the entire experiment denoted by a tilde,
\begin{equation}\label{eq:mpretain}
      \E[(Z_0-\widetilde Z_0)^2
             \mathbf1_{\Theta\cap\widetilde\Theta}]\ge 2v
\end{equation}
if $M_0$ is sufficiently large. Indeed the full expectation
is $4v$. By Lemma~\ref{lem:relative} the squared deviation of
each of the four widths from its mean on its own exceptional
event costs at most $\epsilon v$ for any prescribed small $\epsilon$.
On the exceptional events of the other independent samples it
costs at most $v$ times their probability, which is small by
\eqref{eq:mpradius} and \eqref{eq:mpwidth}. Apply Cauchy--Schwarz
to the four centered terms. Also $\Theta\subseteq N_0$ for large $m$.

For almost every pair of parameters in this range the two
conditional laws of $w$ have common mass at least $c>0$,
where common mass means one minus total variation distance.
To verify this, in each of the $k-1$ blocks other than $j$ (only) restrict to distinct
maximizing indices for the two points. Condition on the same
choices of indices and signs for the two parameters. The mixing
weights are identical and sum to $(1-1/m)^{k-1}$.
We have the following independent observations given these choices
and the parameter.
\begin{itemize}
\item The $m-1$ observations in block $j$ have density $f_j$
since its allowed widths are determined by $\theta$. Ordinary
coordinates in the other blocks also have trapezoid densities,
using the actual radii in $\theta$.
\item In each other block two special coordinates are shifted
uniforms of lengths equal to one or the other actual radius.
With the same signs and indices their overlaps tend to one.
\end{itemize}
All the radii involved lie within $\epsilon_m=M_0K_0\alpha$ of one.
The affinity $\int\sqrt{fg}$ between any two of the corresponding
ordinary densities is at least $1-C/m$. Indeed compare each with
the triangle of radius $1+\epsilon_m$ by the ramp estimate above.
The squared $L^2$ distance of the square roots is bounded by the
chi-square divergence, here at most
$C\epsilon_m^2\log(\mathrm e/\epsilon_m)\le C'/m$.
Use the triangle inequality on square roots. Multiplication of
affinities gives a positive lower bound for the product. The total
variation distance is at most the square root of one minus the
squared affinity by Cauchy--Schwarz. This proves the common mass
bound after averaging over the choices.

For any predictor $g(w)$ integrate the two squared prediction
errors over the common part, obtaining a lower bound
$c(Z_0-\widetilde Z_0)^2/2$ for their sum.
Average over both parameters restricted as in \eqref{eq:mpretain}
and take $g$ to be the conditional mean on $N_0$.
This proves \eqref{eq:mpoverlap}.

\subsection*{Recovering a strict gain}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:midpoint}]
Use the two scalar gains from \cite[Section~7]{Goel2026LS}.
For clarity we recall the reduction with the unscaled widths.
For coordinate $i$ of any block $j$ put $f=f_j(u)$,
$\ell=\ell_j(u)$, $F=\E[f\mid w]$ and $Q_0=\E[f\ell^2\mid w]/F$.
The nonnegative integrands are
\[
      I_{ji}(u)=2\E[f\log(f/F)-f+F],\qquad
      J_{ji}(u)=\E[f\phi(\ell^2/Q_0)] .
\]
Terms multiplied by $f=0$ are zero. Where $F=0$ set both
integrands' conditional contributions to zero.
We have
\begin{align*}
 A_*&\ge\sum_{ji}\int I_{ji}(u)\,du-Cmv,\\
 B_*&\ge\sum_{ji}\int J_{ji}(u)\,du-Cmv .
\end{align*}
Indeed $h(s)\ge\sum_{ji}h(s_{ji}\mid w)$, with each conditional
entropy equal to $\E h(f_j)+\tfrac12\int I_{ji}$.
For the covariance use the diagonal pivot bounds above, since
$Q_0$ at the sampled coordinate is $\E[\ell_{ji}^2\mid s]$
by conditional reweighting. Its expected logarithm is
$\E\int f_j\log\ell_j^2+\int J_{ji}$. The quantities are finite
by the bounded densities of midpoint marginals, the trapezoid
formulas and integrability of the logarithms of the widths.

To bound the costs uniformly even for tiny $v$, put $x=b_j/\E b_j$.
By \eqref{eq:directlog}, $\E\phi(x)=-\E\log x\le C v$
since $\E b_j$ is bounded below. Also $\log\E x^2\le C v$.
For the independent copy $x'$,
\[
        \phi\big(\min(x,x')/\max(x,x')\big)
                        \le C\big(\phi(x)+\phi(x')\big)
\]
by Taylor on $[1/2,2]^2$ and the logarithmic bound off this square.
Indeed the left side is at most $|\log x|+|\log x'|$ and a
variable outside $[1/2,2]$ contributes at least a positive constant
to the right side. These estimates applied to the two exact
trapezoid formulas after subtracting $\log\E b_j^2$ and their
respective constants give the stated costs.

Return to the block $j$ attaining $v$. Take $u=1-a$ for
$\tau\le a\le1/4$ and restrict both nonnegative integrands to
$N_0$. There $\ell=Z_0/2-u$ and both $f,\ell$ are comparable
to $a$. Given $w$, minimizing the second conditional mean over
positive $Q_0$ sets it equal to the $f$-weighted mean of
$\ell^2$ on $N_0$, if this event has positive conditional
probability. Since $\phi$ has a quadratic lower bound about one
on the resulting compact positive range,
\[
   J_{ji}(u)\ge \frac{c}{a^3}
       \E[\Pr(N_0\mid w)\Var(\ell^2\mid w,N_0)]\ge c'v/a
\]
by \eqref{eq:mpoverlap} and the lower derivative bound for
$\ell^2$ in $Z_0$. For the first conditional mean minimize over
positive $F$ to get the conditional mean of $f$ on $N_0$.
The second derivative of $f\log f$ then gives
\[
    I_{ji}(u)\ge \frac{c}{a}
         \E[\Pr(N_0\mid w)\Var(f\mid w,N_0)]\ge c'v/a-Cav.
\]
For the last step use
\[
  |f-\ell/(\E b_j)^2|\le
                 Ca\big(|b_j-\E b_j|+|b'_j-\E b_j|\big)
\]
on $N_0$ and $\Var(U+V)\ge\Var(U)/2-\Var(V)$ for scalar variables.
Integrating and summing over the $m$ coordinates of this block
gives a lower bound $c m v\log m-Cmv$ for each comparison.
This proves the strict signs for sufficiently large $m$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:polytope}]
Let $L$ be the span of the exposed face translated by $-\mathbf1$,
and use matrices $U,V$ with orthonormal columns spanning $L,L^\perp$,
respectively. For $r\in P$,
\[
             |V^\top(r-\mathbf1)|\le C_P\sum_j(1-r_j)
\]
by checking the finitely many vertices and taking convex combinations.
In the variables $r=\mathbf1+\tau Uu+\tau^2 Vv$ the unnormalized
density $\prod_j r_j^{m-1}\mathbf1_P(r)$ is therefore bounded by
$C_P\exp(-c_P|u|^2-c_P|v|)$ by the log product bound above.
It is bounded below on a fixed open ball for large $m$. Indeed
take $Uu$ in a small relatively open ball in the relative interior
of the translated face. Every facet constraint active at $\mathbf1$
either has strict slack in this direction or annihilates $L$.
For the latter constraints take $Vv$ in a small ball about the
projection onto $L^\perp$ of an inward direction. The two scales
ensure feasibility for large $m$, and Taylor gives the lower bound
since $\sum_j(Uu)_j=0$. This includes $D=0$ by omitting $u$.

Thus in these variables the covariance has eigenvalues bounded
above and away from zero. By comparison of quadratic forms,
$\Gamma$ has $D$ eigenvalues of order $\tau^2$ and the remaining
ones of order $\tau^4$. This proves the two midpoint assertions
by \eqref{eq:mpasym}. Finally radial integration has factor
$2^{km}m^k$ and the change of variables has Jacobian
$\tau^{2k-D}$, giving $|K|\asymp_P 2^{km}m^{D/2}$.
Since $\sum_j m\log\E b_j^2=O_k(1)$, the formula for $G$ follows.
\end{proof}

\section{The midpoint entropy for any number of blocks}\label{sec:extra}

Return to the normalization $\E b_i=1$, $v_i=\Var b_i$ of
Section~\ref{sec:direct}. We now allow arbitrary $k$ and unequal
block sizes in the random intersection comparison.

\begin{theorem}\label{thm:extra}
There are absolute constants $c>0$ and $m_0\ge3$ such that
\begin{equation}\label{eq:extra}
 \min_i m_i\ge m_0\quad\Longrightarrow\quad
    \min\{A_*(K),\mathcal D(K)\}\ge
                     c\sum_{i=1}^k m_i\log\log(m_i)\,v_i .
\end{equation}
In this range, both $A_*$ and $\mathcal D$ are strictly positive unless $P$
is a coordinate box, in which case both vanish.
\end{theorem}

The order of the logarithmic factor is sharp even for two equal
blocks. In the example of \cite[Section~9]{Goel2026LS} with fixed
$0<\delta<1/8$, the radius constraints are $r_1,r_2\le1+\delta$
and $r_1+r_2\le2$. The permitted radii have variance of order $1/m$
and means tending to one in the original normalization. There
$A_*=\log\log m+O(1)$ and $\mathcal D=2\log\log m+O(1)$.
Here we need only a lower bound on $B_*$ of order
$-\sum_i m_i v_i$. All constants in this section are absolute.

\subsection*{Observing a midpoint coordinate}

Write $W_i=(X_{\hat i},Y_{\hat i})$ for all original blocks
apart from block $i$ in each sample. Given $W_i$, the midpoint
coordinates in block $i$ are independent with common trapezoid
density $f_i$ of radii $b_i,b'_i$ from Section~\ref{sec:midpoint}.
Put
\[
           J=h(s)-\sum_i m_i\E h(f_i),\qquad V_0=\sum_i m_i v_i .
\]
Then $A_*\ge 2J-CV_0$ and $B_*\ge-CV_0$. Indeed for
$q_i=\min(b_i,b'_i)/\max(b_i,b'_i)$ and $\phi(x)=x-1-\log x$,
the trapezoid formulas give
\[
  2h(f_i)=1+\log b_i+\log b'_i+\phi(q_i),\qquad
  \int f_i\log\ell_i^2=-1+\log b_i+\log b'_i-\phi(q_i),
\]
where $\ell_i$ is the conditional half-length of the difference
coordinate. The conditional variance pivot bound and Jensen as
in Section~\ref{sec:midpoint} give
$\E\log\det(3\Cov(t\mid s))\ge\sum_i m_i\E\int f_i\log\ell_i^2$.
Use \eqref{eq:directlog}, $\log\E b_i^2\le v_i$ and
$\phi(q_i)\le C(\phi(b_i)+\phi(b'_i))$ as there. These estimates
give absolute constants by summing with the individual weights
$m_i$.

From each scalar midpoint $s_{ia}$ independently generate a discrete
observation $Z_{ia}$ by a channel depending only on that scalar
and $m_i$. For any deterministic order, writing $\mathcal F$ for
all preceding observations and $H$ for discrete entropy, we have
\begin{equation}\label{eq:extrachain}
 J\ge H(Z)-\sum_{ia}H(Z_{ia}\mid W_i)
                      =\sum_{ia} I(Z_{ia};W_i\mid\mathcal F).
\end{equation}
In fact, the difference in the inequality is
$h(s\mid Z)-\sum_{ia}h(s_{ia}\mid Z_{ia},W_i)\ge0$.
Expand by the chain rule and condition further on $W_i$ in each
term. Given $W_i$ the scalar and its own observation are jointly
independent of all other midpoints and observations. This also
proves the equality. Finiteness follows from the finite alphabets,
bounded compactly supported midpoint densities and the integrable
logarithms of the widths.

Fix a smooth function $\chi$, supported in $(1,2)$, with
$0\le\chi\le1$ and positive integral. Put
$L_i=\lfloor(\log_2 m_i)/8\rfloor$. At scalar input $x$, for
$1\le j\le L_i$, give symbol $j$ probability
\[
         p_j(x)=\tfrac14\big(h_j^2+\chi((1-x)/h_j)\big),
                          \qquad h_j=2^{-j-3}.
\]
Assign the remaining probability to symbol zero. It is at least
$1/2$ by disjointness of the supports.

\subsection*{Information in the preceding observations}

Consider a prefix of the order with $n_i$ observations in block
$i$. For any real test $T$ of these observations let
$g(r)=\E[T\mid r]$. We claim
\begin{equation}\label{eq:extratest}
 \Var g(r)\le C\left(\max_i
       \frac{L_i n_i+2^{4L_i}}{m_i-1}\right)
                                    \E\Var(T\mid r,r').
\end{equation}

Given $r,r'$ expose also the maximizing indices and their signs
in every block of each sample. These labels, denoted collectively
by $D$, are independent of the radii. Given $r,r',D$ all scalar
observations are independent by integration on the cube faces.
In an ordinary position the input to the channel is the mean
of independent uniforms of radii $r_i,r'_i$. In at most two
positions per block one or both uniforms are replaced by specified
signed endpoints.

Consider the derivative in $\log r_i$ of a scalar log probability
given $r,r',D$, evaluated at the sampled symbol. Its conditional
mean is zero, and its second moment is the sum over the symbols
of the squared probability derivative divided by the probability.
In an ordinary position the derivative of each averaged probability
equals its average with the first uniform replaced by equiprobable
endpoints minus its original average. Both midpoint laws have
density at most $1/r'_i$. Thus for symbol $j>0$ the derivative
has magnitude at most $C h_j/r'_i$, and the probability is at
least $h_j^2/4$. For symbol zero the derivative is at most
$C/r'_i$ in magnitude by summation. The second moment of the
logarithmic derivative is therefore at most $C L_i/(r'_i)^2$.

We have $\E(r'_i)^{-2}\le C$ uniformly. Indeed, apply
\eqref{eq:directBL} before any observations to $1/r_i$, first
restricting the domain as in its proof. The inverse square is
integrable by the radius density when $m_i>2$, and
$\Var(1/r_i)\le\E r_i^{-2}/(m_i-1)$. Thus
\[
  |(\E r_i)(\E r_i^{-1})-1|
       \le\sqrt{\Var r_i\Var(r_i^{-1})}
       \le (C/m_i)\E r_i^{-1},
\]
using $\Var r_i\le C/m_i$ and absorbing the variance term in
the inverse second moment. Now $\E r_i=m_i/(m_i+1)$ gives
the bound for large sizes.

In an exceptional position with the first input still uniform,
each probability derivative is at most one in magnitude by
endpoint differentiation. If the first input is a signed endpoint,
the derivative for symbol $j>0$ is bounded by
$C r_i/h_j$ and vanishes when $r_i>2+r'_i$, since the channel
is constant outside $[-1,1]$. Averaging its square over $r'$
therefore costs at most $C/h_j^2$ since $\E(r'_i)^2\le C$.
Dividing by the probability floor and summing the geometric
series costs at most $C2^{4L_i}$. This covers symbol zero as
well by the sum of the derivative bounds.

Let $S_i$ be the sum of these log probability derivatives in
block $i$. They are centered and mutually orthogonal across
blocks given $r,r',D$, hence also given $r$ after averaging over
the second sample $r'$ and the labels $D$. Averaging over
the independent second sample as above gives
$\E[S_i^2\mid r]\le C(L_i n_i+2^{4L_i})$. We have
\[
       r_i\partial_i g=\E[(T-\E[T\mid r,r',D])S_i\mid r].
\]
Differentiation is justified locally on positive radii by scaling
fixed uniforms and using the smooth finite channel. Applying
Bessel's inequality conditionally given $r$ (with the test centered
given $r,r',D$), followed by \eqref{eq:directBL}
in the original radius law, proves \eqref{eq:extratest}.

Order observations by increasing $u=L_i a/m_i$,
$1\le a\le m_i$, resolving ties arbitrarily. For the past before
each step, $n_l L_l\le u m_l$ for every block $l$, and
$2^{4L_l}\le\sqrt{m_l}$. Put $F_i=b_i+b'_i-2$. For any predictor
$T$ from the past, since $\E F_i=0$, subtracting $\E T$ from $T$
only decreases $\|F_i-T\|_2$, so we may assume $\E T=0$ and hence
$\E g(r)=0$. As $\E[F_i\mid r]=b_i-1$ and $F_i$ is determined
by $r,r'$, contracting the error by conditional expectation gives
\[
 \sqrt{v_i}\le\|F_i-T\|_2+\sqrt{\Var g(r)}
                      \le (1+C\sqrt{1+u})\|F_i-T\|_2 .
\]
Taking the best predictor gives
\begin{equation}\label{eq:extrares}
              \E\Var(F_i\mid\mathcal F)\ge c v_i/(1+u).
\end{equation}

\subsection*{The gain in the next observation}

\begin{proof}[Proof of Theorem~\ref{thm:extra}]
Put $\delta=m_i^{-1/3}$ and let $N$ be the event that $b_i,b'_i$
are both within $\delta$ of one. By \eqref{eq:directtail}
and independence,
\[
   \E[(F_i^2+\delta^2)\mathbf1_{N^c}]\le C e^{-c m_i^{1/6}}v_i .
\]
Indeed when one radius is exceptional, the other squared deviation
costs $v_i$ times that exceptional probability, itself exponentially
small by \eqref{eq:directtail} after division by $\delta^2$.
The predictor equal to the conditional mean of $F_i$ given
$\mathcal F,N$, taken to be zero on null events, has magnitude
at most $2\delta$. Comparing its squared error with
\eqref{eq:extrares} and using $u\le L_i$ gives
\[
   \E[\Pr(N\mid\mathcal F)\Var(F_i\mid\mathcal F,N)]
                                  \ge c v_i/(1+u)
\]
for sufficiently large $m_i$.

Given $\mathcal F,W_i$ the symbol probabilities are obtained by
averaging the channel against $f_i$. On $N$, for $m_i$ large we
have $\delta\le h_{L_i}/4$, so every bump lies on the descending ramp at positive
coordinates of the density. For $j>0$ put $h=h_j$,
$A=\int x\chi(x)\,dx$ and $B=\int\chi(x)\,dx$. The probability
of symbol $j$ is then
\begin{align*}
 P_j&=\frac14\left(h^2+\frac{h^2 A+h B F_i/2}{b_i b'_i}\right)\\
    &=\frac{h^2(1+A)}4+\frac h4(B/2-h A)F_i+
                  O\big(h\delta(|b_i-1|+|b'_i-1|)\big),
\end{align*}
using $b_i b'_i=1+F_i+(b_i-1)(b'_i-1)$. Here $P_j\le C h^2$
and the linear coefficient is at least $ch$ since $h\le1/16$
and $A\le2B$.

As $N$ is determined by $W_i$, we may retain just the conditional
information on $N$ by the chain rule. For each symbol the Jensen
gap of $x\log x$ there is at least the conditional variance of
$P_j$ divided by $C h_j^2$, by the second derivative.
Using $\Var(U+V)\ge\Var(U)/2-\Var V$ in the expansion gives
\[
 I(Z_{ia};W_i\mid\mathcal F)\ge
    \sum_{j=1}^{L_i}\left(\frac{c v_i}{1+u}-C\delta^2 v_i\right)
                     \ge\frac{c' L_i v_i}{1+u}.
\]
Here the error is absorbed since $\delta^2(1+L_i)$ tends to zero.
Summing over $a$ with $u=L_i a/m_i$ and comparing with the
integral gives $J\ge c\sum_i m_i\log(1+L_i)v_i$ by
\eqref{eq:extrachain}. The bounds at the start of this section
now give \eqref{eq:extra} after increasing the absolute size
threshold. When all $v_i$ vanish, $P$ is a box as in
Theorem~\ref{thm:direct}, and conversely boxes give equality.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}